\documentclass[11pt]{article}
\usepackage[margin=1.15in]{geometry}
\usepackage{amsmath,amsthm,amssymb}
\usepackage[hidelinks]{hyperref}

\hypersetup{pdftitle={The sharp fractional perimeter deficit near the disk},
  pdfauthor={Yiheng Fang}}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\R}{\mathbb R}
\newcommand{\T}{\mathbb T}
\newcommand{\Z}{\mathbb Z}
\newcommand{\av}[1]{\langle #1\rangle}
\newcommand{\ind}{\mathbf 1}
\newcommand{\norm}[1]{\lVert #1\rVert}
\newcommand{\G}{\mathcal G}
\newcommand{\HH}{\mathcal H}
\newcommand{\dd}{\,d}
\DeclareMathOperator{\diver}{div}
\DeclareMathOperator{\Impart}{Im}
\allowdisplaybreaks[1]

\title{The sharp fractional perimeter deficit near the disk}
\author{Yiheng Fang\thanks{New York University. ORCID: 0009-0002-0607-1355.}}
\date{}

\begin{document}
\maketitle

\begin{abstract}
Among planar sets of area $\pi$ and perimeter $2\pi(1+d)$, we determine
the supremum of the fractional perimeter deficit through order $d^2$ as
$d\downarrow0$. For every fixed $0<s<1$, the linear coefficient is
$s(s+2)/3$ and the quadratic coefficient is strictly positive.
Consequently the disk fails to minimize $P-\gamma P_s$ locally at the
critical coupling for stability, even among smooth strictly convex sets.
Optimizing the fourth Fourier mode reverses the sign of the correction
obtained along ellipses. To obtain the upper bound
for arbitrary sets of finite perimeter, we replace short arcs by chords
and control the change in fractional perimeter by the length saved and
a coercive remainder in the expansion on radial graphs.
\end{abstract}

\section{Introduction}

Fix $0<s<1$ and let $B$ be the unit disk in $\R^2$. We consider the
fractional perimeter
\[
 P_s(E)=\int_E\int_{\R^2\setminus E}|x-y|^{-2-s}\dd y\dd x
\]
and the De Giorgi perimeter $P(E)=|D\ind_E|(\R^2)$. Throughout, the
admissible sets are measurable subsets of $\R^2$ of area $\pi$ and
finite perimeter. We write
\[
 D(E)=\frac{P(E)}{2\pi}-1,\qquad
 S(E)=\frac{P_s(E)}{P_s(B)}-1.
\]
How large can $S(E)$ be if $D(E)$ is prescribed and small? Define
\begin{equation}\label{eq:sup}
 M_s(d)=\sup\{S(E): |E|=\pi,\ P(E)<\infty,\ D(E)=d\}.
\end{equation}
The first variation of each perimeter vanishes at the disk under
the area constraint. The second variations single out the second
Fourier mode as the most efficient way to increase $S$ at a given
cost in $D$. This leaves the choice of a deformation with that initial
velocity. As we shall see, ellipses and the optimal deformation give
corrections of opposite signs.

\begin{theorem}\label{thm:main}
For each fixed $0<s<1$, set
\begin{equation}\label{eq:constants}
 a=\frac{s(s+2)}{3},\qquad
 K_s=\frac{s(s+2)(1-s)(288+34s^2-5s^3)}{144(4-s)(12-s)}.
\end{equation}
Then
\begin{equation}\label{eq:main}
 M_s(d)=ad+K_s d^2+o(d^2)\qquad(d\downarrow0).
\end{equation}
More precisely, with $\nu=(1-s)/(4(2-s))$, there are constants
$C_s,d_s>0$ such that for $0<d<d_s$,
\begin{equation}\label{eq:rates}
 -C_s d^{5/2}\le M_s(d)-ad-K_s d^2\le C_s d^{2+\nu}.
\end{equation}
For every such $d$ a smooth family of strictly convex sets supplies a
competitor $E_d$ with $D(E_d)=d$ and
$S(E_d)=ad+K_s d^2+O_s(d^{5/2})$.
\end{theorem}

The sign $K_s>0$ resolves the question of local minimality at the
threshold for the energy
\[
 \mathcal F_\gamma(E)=P(E)-\gamma P_s(E).
\]
Indeed, for $\gamma_* = 2\pi/(aP_s(B))$ one has
\begin{equation}\label{eq:energy}
 \mathcal F_{\gamma_*}(E)-\mathcal F_{\gamma_*}(B)
 =-\frac{2\pi}{a}\HH(E),\qquad \HH(E)=S(E)-aD(E).
\end{equation}

\begin{corollary}\label{cor:critical}
At $\gamma=\gamma_*$ the disk is not a local minimizer of
$\mathcal F_\gamma$ under the area constraint. There are smooth strictly
convex competitors with strictly smaller energy whose radial functions
converge to $1$ in $C^k$ for every $k\ge0$.
\end{corollary}

\subsection*{Related results}
Mellet and Wu \cite[Theorem 2.4(ii), Proposition 6.2 and
Theorem 6.3]{MW} proved local minimality below the second variation
threshold and failure of local minimality above it. Their fractional
perimeter $P_s^{\mathrm{MW}}$ counts both orders of each pair, so that
$P_s^{\mathrm{MW}}=2P_s$. For the unit disk the threshold in their
energy $P-\alpha s(1-s)P_s^{\mathrm{MW}}$ is
\[
 \alpha_*=\frac{2\pi}{a\,s(1-s)P_s^{\mathrm{MW}}(B)},\qquad
 2\alpha_*s(1-s)=\gamma_*
\]
by \cite[(6.9)]{MW}. At equality the constrained second variation is
nonnegative. Corollary~\ref{cor:critical} shows that the energy decreases
at fourth order along a suitable deformation.

Di Castro, Novaga, Ruffini and Valdinoci \cite{DNRV} obtained a global
comparison of the form $S(E)\le C_sD(E)$.
Frank and Ivanisvili \cite{FI} proved that the disk maximizes fractional
perimeter at fixed planar perimeter when the area is free. Lin, Yang,
Yang, Yuan and Zhang \cite{LY} obtained the sharp planar inequality
for bounded $C^1$ domains. Frank et al.\ \cite{FIL} proved the
corresponding result in every dimension and a stronger comparison of
isoperimetric deficits. In dimension two their bound gives
\[
 S(E)\le \left(1+\frac{c_{2,s}}s D(E)\right)^s-1
 \le c_{2,s}D(E),\qquad a<s<c_{2,s}<1
\]
by \cite[Theorem 1.2 and Remark 2.2]{FIL}. The optimal global constants
are discussed in \cite[Remark 2.10]{FIL}. Theorem~\ref{thm:main}
determines the local behavior when both area and perimeter are fixed.
In particular, $M_s(d)/d$ approaches its limit from above.

The analysis on graphs is related to the study of nearly spherical sets
and second variations for nonlocal energies by Figalli, Fusco, Maggi,
Millot and Morini \cite{FFMMM}. Alberti, Cozzi, Massaccesi and Mirmina
\cite{ACMM} proved stability of the ball among nearly spherical sets
for a scale-invariant ratio of two fractional perimeters of orders
$0<s<t<1$. For bifurcation
from balls in liquid-drop problems with other nonlocal interactions,
see De Regibus, Grossi and Musso \cite{DGM}.

\subsection*{The argument}
After centering and rotation, write the mean-zero perturbation of the
radius as $x\cos 2\theta$ plus the first and higher modes. The quadratic
part of $\HH$ is negative definite on frequencies $k\ge3$. At cubic
order two copies of $\cos 2\theta$ couple only to $\cos 4\theta$.
Completing the square thus selects a fourth harmonic of size $\beta x^2$.
We compute the remaining scalar quartic term by evaluating both
perimeters on ellipses. Sections~\ref{sec:taylor} and~\ref{sec:graph}
give the resulting estimate, including a negative multiple of
$\norm{z}_{H^1}^2$, where $z$ is the deviation of the higher modes from
the optimal fourth harmonic.

Small perimeter deficit alone gives no uniform control of the tangent
to the boundary. In Sections~\ref{sec:approx} and~\ref{sec:chords} we
pass to polygons, isolate one long boundary curve, and replace by chords
the arcs on which its tangent deviates too much from that of the circle.
If the arcs have total parameter length $m$, we bound the change in
fractional perimeter by $C_s m^{2-s}$. The available bound on $m$ alone is
insufficient at order $d^2$. The key estimate in
Section~\ref{sec:upper} is
\[
 \eta^2 m\le C_s\bigl(\sigma+\norm{z}_{H^1}^2\bigr),
\]
where $\eta$ is the threshold for the tangent error and $\sigma$ is
the length saved by the chords. The length saving controls the
oscillation of the tangent about its average on each arc. The radial
component of that average persists in the new graph, where the higher
modes control it up to an error of order $\sqrt d$. Choosing $\eta$
so that $m^{1-s}=o(\eta^2)$ allows us to absorb the fractional error.

We write $K=K_s$. Positive constants $C_s,c_s$ may change from line
to line and depend only on $s$. Constants without a subscript are
absolute unless otherwise stated.

\section{Expansion on radial graphs}\label{sec:taylor}

On $\T=\R/(2\pi\Z)$ let $e_\theta=(\cos\theta,\sin\theta)$ and put
\[
 \av{f}=\frac1{2\pi}\int_\T f(\theta)\dd\theta,\quad
 \norm{f}_H^2=\av{f^2+(f')^2},\quad
 \norm{f}_W=\norm{f}_\infty+\norm{f'}_\infty.
\]
For a real mean-zero Lipschitz function $u$ with $\norm{u}_W$ small,
let $G(u)$ be the open
region of radius
\begin{equation}\label{eq:radius}
 R(\theta)=c(1+u(\theta)),\qquad c=(1+\av{u^2})^{-1/2}.
\end{equation}
This parametrizes graphs of area $\pi$, with inverse
$u=R/\av{R}-1$. In formulas on graphs we abbreviate $D(G(u))$ to
$D(u)$, and likewise for $S$ and $\HH$. Put $p=2-s$ and
$\rho=|e_\theta-e_\phi|$. Define the bilinear form
\[
 T(f,g)=\frac{1}{2P_s(B)}
 \int_{\T^2}\frac{(f(\theta)-f(\phi))(g(\theta)-g(\phi))}
 {\rho^{2+s}}\dd\theta\dd\phi.
\]
Finiteness of $P_s$ on admissible sets follows, for instance, from
Lemma~\ref{lem:bv} below.

\subsection{The Taylor expansion}
The error estimate we need distinguishes the second harmonic
$h(\theta)=\cos 2\theta$ from the rest of the perturbation.

\begin{lemma}\label{lem:taylor}
For $J=S,D$ we have
\[
 J(u)=Q_J(u)+C_J(u)+U_J(u)+\mathcal R_J(u),
\]
where $U_J$ is a continuous homogeneous polynomial of degree four on
the mean-zero subspace of $W^{1,\infty}(\T)$, and
\begin{align}
 Q_S(u)&=T(u,u)-\frac{sp}{2}\av{u^2},
 & Q_D(u)&=\frac12\av{(u')^2-u^2}, \label{eq:quad}\\
 C_S(u)&=-\frac{sp(p-1)}6\av{u^3}-\frac s2 T(u,u^2),
 & C_D(u)&=-\frac12\av{u(u')^2}. \label{eq:cubic}
\end{align}
The multilinear forms associated to each polynomial of degrees two
through four are bounded by $C_s$ times the product of the $H$ norms
of any two arguments and the $W$ norms of the others. If $u=xh+w$
and $\epsilon=|x|+\norm{w}_W$ is small, then
\begin{equation}\label{eq:tayerr}
 \big|U_J(u)+\mathcal R_J(u)-x^4 U_J(h)\big|
 \le C_s\epsilon\big(x^4+\norm{w}_H^2\big).
\end{equation}
In particular,
$|J(u)-Q_J(u)|\le C_s\norm{u}_W\norm{u}_H^2$.
\end{lemma}

\begin{proof}
For later use we recall the perimeter formula for a positive Lipschitz
radius $R$. Write $X_r,X_\theta$ for the components of a smooth compactly
supported field in the frame $(e_\theta,e'_\theta)$. Integrating
$\partial_r(rX_r)+\partial_\theta X_\theta$ up to $R(\theta)$ gives the
outward flux
\begin{equation}\label{eq:flux}
 \int_\T (R X_r-R' X_\theta)\big|_{r=R(\theta)}\dd\theta.
\end{equation}
The boundary parametrization is injective, so the total variation
of this vector measure is $\int_\T\sqrt{R^2+(R')^2}\dd\theta$.
Indeed its unit normal can be approximated in boundary $L^1$ by
continuous compactly supported fields, followed by projection onto
the unit ball and mollification. Thus
\begin{equation}\label{eq:classical}
 1+D(u)=c\av{\sqrt{(1+u)^2+(u')^2}}.
\end{equation}
The integrand through degree three is
$1+u+(u')^2/2-u(u')^2/2$, which yields the classical terms.

For the fractional perimeter fix two distinct angles and set
\[
 k(r,t)=\frac{rt}{((r-t)^2+rt\rho^2)^{1+s/2}},\qquad
 F(A,B')=\int_0^A\int_{B'}^\infty k(r,t)\dd t\dd r .
\]
Subtracting the two diagonal terms and using symmetry gives
\begin{align*}
 &F(A,B')+F(B',A)-F(A,A)-F(B',B')\\
 &\hspace{35mm}=\int_{B'}^A\int_{B'}^A k(r,t)\dd r\dd t .
\end{align*}
Both integration limits reverse if $A<B'$. Homogeneity gives
$F(A,A)=A^p F(1,1)$, and rotation invariance gives
$\int_\T F(1,1)\dd\phi=P_s(B)/(2\pi)$. With
$A=1+u(\theta)$ and $B'=1+u(\phi)$, symmetrization and scaling now give
\begin{equation}\label{eq:radial}
 1+S(u)=c^p\left(\av{(1+u)^p}
 +\frac{1}{2P_s(B)}\int_{\T^2}\int_{B'}^A\int_{B'}^A
 k(r,t)\dd r\dd t\dd\theta\dd\phi\right).
\end{equation}
Write $v=u(\phi)$, $\Delta=u(\theta)-v$, $\xi=\Delta/\rho$ and
substitute $r=1+v+\lambda\Delta$, $t=1+v+\mu\Delta$. The integral
over the square becomes
\[
 \rho^{-s}\xi^2\int_{[0,1]^2}
 \frac{rt}{[rt+(\lambda-\mu)^2\xi^2]^{1+s/2}}\dd\lambda\dd\mu.
\]
The averaged factor is smooth with uniformly bounded derivatives
through order five near the origin in $(u(\theta),v,\xi)$. Its
constant and linear terms are $1-s(u(\theta)+v)/2$. Inserting these
in \eqref{eq:radial} and expanding $c^p$ gives
\eqref{eq:quad} and \eqref{eq:cubic}, since
$\Delta^2(u(\theta)+v)=\Delta(u(\theta)^2-v^2)$.

To estimate the remainders, use the function and measure
\[
 Z_f=|f(\theta)|+|f(\phi)|+
       \frac{|f(\theta)-f(\phi)|}{\rho},\qquad
 \dd\mu_s=\rho^{-s}\dd\theta\dd\phi
\]
for the double integral, and $Z_f=|f|+|f'|$ with Lebesgue measure
for local terms. In either case
\begin{equation}\label{eq:Z}
 \norm{Z_f}_\infty\le C\norm{f}_W,\qquad
 \int Z_f^2\le C_s\norm{f}_H^2 .
\end{equation}
Indeed, for $|b|\le\pi$ the chord is comparable to $|b|$ and
$\norm{f(\cdot+b)-f}_2\le |b|\norm{f'}_2$. The remaining weight
$|b|^{-s}$ is integrable. Cauchy--Schwarz on these finite measure
spaces, or on their products for terms from the scale factor, proves
the multilinear estimates.

Before scaling, the Taylor remainders are bounded by
\[
 C_s\int Z_u^5\le C_s\bigl(|x|^5+\norm{w}_W^3\norm{w}_H^2\bigr).
\]
Expanding the scale factor through $\av{u^2}^2$ costs
$O_s(\norm{u}_H^6)$. Products of total degree at least five in the
resulting polynomials cost $O_s(\norm{u}_W\norm{u}_H^4)$, by
\eqref{eq:Z} and the vanishing of the integrated linear terms.
Finally the quartic terms containing $w$ are bounded by
\[
 C_s\bigl(|x|^3\norm{w}_H+\epsilon^2\norm{w}_H^2\bigr).
\]
Using $2x^2\norm{w}_H\le x^4+\norm{w}_H^2$ and
$\norm{u}_H+\norm{u}_W\le C\epsilon$ proves \eqref{eq:tayerr}.
Taking $x=0$ and estimating the cubic gives the last assertion.
\end{proof}

\subsection{The quadratic form}
Write $u_k$ for the orthogonal projection onto the span of
$\cos k\theta,\sin k\theta$ for $k\ge1$, and $u_0=\av{u}$.
Parseval's identity at each angular difference, followed by
integration of nonnegative terms, gives
\begin{equation}\label{eq:eigen}
 T(u,u)=\sum_{k\ge1}\lambda_k\av{u_k^2},\qquad
 \lambda_k=\frac{2\pi}{P_s(B)}
 \int_0^{2\pi}\frac{1-\cos(kb)}{(2\sin(b/2))^{2+s}}\dd b.
\end{equation}
Put $\lambda_0=0$ and $j_k=\lambda_{k+1}-\lambda_k$.

\begin{lemma}\label{lem:gap}
The increments satisfy
\begin{equation}\label{eq:rec}
 j_0=\frac{sp}{2},\qquad
 j_k=\frac{2k+s}{2k-s}j_{k-1}\quad(k\ge1).
\end{equation}
Define
\[
 g_k=\frac a2(k^2-1)-(\lambda_k-\lambda_1),\qquad
 \G(v)=\sum_{k\ge3}g_k\av{v_k^2}.
\]
Then $g_1=g_2=0$, $Q_S(u)-aQ_D(u)=-\G(u)$ for mean-zero $u$, and
\begin{equation}\label{eq:gap}
 c_s\norm{v}_H^2\le\G(v)\le C_s\norm{v}_H^2
 \quad\text{if }v_0=v_1=v_2=0 .
\end{equation}
\end{lemma}

\begin{proof}
A disk translated by $(t,0)$ has radius
$t\cos\theta+\sqrt{1-t^2\sin^2\theta}$. Its normalized perturbation
is $t\cos\theta+O_W(t^2)$, where the subscript indicates the norm
of the error. Since $S=0$, \eqref{eq:quad} gives $\lambda_1=sp/2$.
Subtract successive eigenvalues in \eqref{eq:eigen} and put $b=2y$.
Then $j_k$ is a fixed positive multiple of
$\int_0^\pi \sin((2k+1)y)\sin^{-1-s}y\dd y$. With the same factor,
$j_k-j_{k-1}$ and $j_k+j_{k-1}$ correspond respectively to
\[
 2\int_0^\pi\cos(2ky)\sin^{-s}y\dd y,\qquad
 2\int_0^\pi\sin(2ky)\cos y\sin^{-1-s}y\dd y.
\]
Integration by parts makes the latter $2k/s$ times the former,
since $\sin(2ky)\sin^{-s}y$ vanishes at both endpoints. This proves
\eqref{eq:rec}, whence $j_1=3a/2$ and $\lambda_2=2s$.

The ratios $j_k/(2k+1)$ decrease strictly because
$(2k+s)(2k-1)<(2k-s)(2k+1)$. Summing the increments of $g_k$
starting at $g_2=0$ gives, for $k\ge3$,
\[
 0<\left(\frac a2-\frac{j_2}{5}\right)(k^2-4)
 \le g_k\le\frac a2(k^2-1).
\]
The conclusions follow from \eqref{eq:quad} and Parseval's identity.
\end{proof}

\section{Optimization at fourth order}\label{sec:graph}

Suppose the area centroid of $G(u)$ is zero. After rotation we may
write
\begin{equation}\label{eq:modes}
 u=xh+u_1+v,\quad x\ge0,\quad v=\sum_{k\ge3}u_k,\quad
 h=\cos 2\theta,\quad q=\cos 4\theta.
\end{equation}
If $x=0$ the rotation is arbitrary. Set
\begin{equation}\label{eq:z}
 \beta=\frac{s^2-6s+72}{16(12-s)},\qquad z=v-\beta x^2q .
\end{equation}

\begin{proposition}\label{prop:graph}
For centered graphs as in \eqref{eq:modes} with
$\delta=\norm{u}_W$ sufficiently small, one has
\begin{align}
 D(u)&=\frac34x^2+Q_D(v)+O\bigl(\delta(x^2+\norm{v}_H^2)\bigr),
 \label{eq:Dexp}\\
 \HH(u)&=\frac9{16}Kx^4-\G(z)
          +O_s\bigl(\delta(x^4+\norm{z}_H^2)\bigr).
 \label{eq:Hexp}
\end{align}
In particular,
\begin{equation}\label{eq:graph}
 S(u)\le aD(u)+(K+C_s\delta)D(u)^2-c_s\norm{z}_H^2 .
\end{equation}
\end{proposition}

\begin{proof}
The centroid identity $\av{(1+u)^3 e_\theta}=0$ gives
$\norm{u_1}_W\le C\av{u^2}$. Absorbing the contribution of
$\av{u_1^2}$ gives
\begin{equation}\label{eq:center}
 \norm{u_1}_W\le C(x^2+\norm{v}_H^2).
\end{equation}
Thus \eqref{eq:Dexp} follows from Lemma~\ref{lem:taylor} and
$Q_D(u_1)=0$. Since $Q_D(v)\ge(2/5)\norm{v}_H^2$, we have
\begin{equation}\label{eq:Dlow}
 D(u)\ge(3/4-C\delta)x^2+\tfrac14\norm{v}_H^2.
\end{equation}

\medskip
\noindent\emph{The cubic interaction.}
Let $w=u_1+v$, $y=2\av{v q}$ and $C_*=C_S-aC_D$.
Rotation by $\pi/2$ sends $h$ to $-h$, so $C_*(h)=0$.
As $\av{h^2w}=y/4$, we obtain
\begin{align*}
 T(w,h^2)+2T(h,hw)&=(\lambda_4+2\lambda_2)y/4,\\
 C_D'(h)[w]&=\tfrac12\av{((h')^2+2hh'')w}=-6y/4 .
\end{align*}
Here we polarized \eqref{eq:eigen} and used
$(h')^2+2hh''=-2-6q$ after integration by parts. Hence
$C_*'(h)[w]=Ly$, where
\begin{equation}\label{eq:L}
 L=\frac14\left(-\frac{sp(p-1)}2
       -\frac{s}{2}(\lambda_4+2\lambda_2)+6a\right).
\end{equation}
The first two projections are bounded on $W^{1,\infty}$, so
$|x|+\norm{w}_W\le C\delta$. All cubic terms with at least two
copies of $w$ cost $O_s(\delta\norm{w}_H^2)$, and
\eqref{eq:center} gives $\norm{w}_H^2\le C(x^4+\norm{v}_H^2)$.
Writing $U_*=U_S(h)-aU_D(h)$, Lemmas~\ref{lem:taylor}
and~\ref{lem:gap} now yield
\[
 \HH(u)=U_*x^4+Lx^2y-\G(v)
        +O_s\bigl(\delta(x^4+\norm{v}_H^2)\bigr).
\]
By \eqref{eq:rec},
\[
 \lambda_4=2s+\frac{3a}{2}\frac{4+s}{4-s}
              \left(1+\frac{6+s}{6-s}\right).
\]
Substitution into $g_4$ and \eqref{eq:L} gives
\[
 g:=g_4=\frac{2s(s+2)(1-s)(12-s)}{(4-s)(6-s)},\qquad
 L=g\beta .
\]
Since $\av{q^2}=1/2$, completing the square gives
\begin{equation}\label{eq:complete}
 \HH(u)=Ax^4-\G(z)+O_s\bigl(\delta(x^4+\norm{z}_H^2)\bigr),
 \qquad A=U_*+\frac g2\beta^2.
\end{equation}
In the error we used the comparability of $x^4+\norm{v}_H^2$
and $x^4+\norm{z}_H^2$.

\medskip
\noindent\emph{Evaluation on ellipses.}
Only the number $A$ remains to be computed. Let
$A_t=\operatorname{diag}(e^t,e^{-t})$ and $E_t=A_tB$.
Parametrizing the boundary gives
$P(E_t)/(2\pi)=\av{|A_t e_\theta|}$. Changing both variables by
$A_t$ in the fractional perimeter gives
\[
 P_s(E_t)=\int_{\R^2}|A_t z|^{-2-s}|B\setminus(B+z)|\dd z.
\]
The area factor is radial, so $P_s(E_t)/P_s(B)$ equals
$\av{|A_t e_\theta|^{-2-s}}$. The direction
$e_\psi=A_t e_\theta/|A_t e_\theta|$ satisfies
$d\psi/d\theta=|A_t e_\theta|^{-2}$ since $\det A_t=1$. Thus
\[
 \frac{P_s(E_t)}{P_s(B)}
 =\av{|A_t^{-1}e_\psi|^s}=\av{|A_t e_\psi|^s},
\]
where the last equality interchanges the axes. For $b=1,s$,
expand $(\cosh(2t)+h\sinh(2t))^{b/2}$ using
$\av{h^2}=1/2$, $\av{h^4}=3/8$. The average is even in $t$, and
\begin{align*}
 \av{|A_t e_\theta|^b}
 &=1+\frac{b(b+2)}4 t^2+f(b)t^4+O_b(t^6),\\
 f(b)&=\frac{b(b+2)(3b^2+6b-8)}{192}.
\end{align*}
In particular,
\begin{equation}\label{eq:ell}
 \HH(E_t)=\bigl(f(s)-a/64\bigr)t^4+O_s(t^6),\qquad
 f(s)-a/64=-\frac{s(s+2)(1-s)(s+3)}{64}.
\end{equation}

The radius of $E_t$ is
\[
 (\cosh(2t)-h\sinh(2t))^{-1/2}
 =1+th+t^2(-1/4+3q/4)+O_W(t^3).
\]
Dividing by its mean gives $x=t+O(t^3)$ and
$v=3t^2q/4+O_W(t^3)$ as $t\downarrow0$. Comparing
\eqref{eq:complete} with \eqref{eq:ell} yields
\[
 A=f(s)-\frac a{64}+\frac g2(\beta-3/4)^2,\qquad
 \beta-\frac34=-\frac{(s+12)(6-s)}{16(12-s)}.
\]
Factoring $s(s+2)(1-s)/(256(4-s)(12-s))$ out of $A$ leaves
\[
 (s+12)^2(6-s)-4(s+3)(4-s)(12-s)=288+34s^2-5s^3 .
\]
Thus $A=9K/16>0$, proving \eqref{eq:Hexp}. Finally,
$x^4\le(3/4-C\delta)^{-2}D(u)^2$ by \eqref{eq:Dlow}.
Using half the lower bound in \eqref{eq:gap} to absorb the error
in $\norm{z}_H^2$ proves \eqref{eq:graph}.
\end{proof}

\subsection{The lower bound and critical coupling}

\begin{proof}[Proof of the lower bound in \eqref{eq:rates} and of
Corollary~\ref{cor:critical}]
For $x>0$ take
\begin{equation}\label{eq:family}
 u=x\cos 2\theta+\beta x^2\cos 4\theta .
\end{equation}
The graph is centered by central symmetry. Its radius converges
smoothly to $1$, so $R^2+2(R')^2-RR''>0$ for small $x$. This gives
strict convexity. Here $z=0$, so Proposition~\ref{prop:graph} gives
\begin{align*}
 D(u)&=\tfrac34 x^2+O(x^3),\\
 \HH(u)&=\tfrac9{16}Kx^4+O_s(x^5)
        =K D(u)^2+O_s(D(u)^{5/2}).
\end{align*}
The function $x\mapsto D(u)$ is analytic near zero by
\eqref{eq:classical} and has derivative $3x/2+O(x^2)$. It therefore
takes every sufficiently small positive value. Since $K>0$,
\eqref{eq:energy} gives a strict decrease in energy.
\end{proof}

\subsection{Rigidity on small graphs}

\begin{corollary}\label{cor:rigid}
Suppose a sequence of centered graphs satisfies $\norm{u}_W\to0$,
$d=D(u)>0$, and $S(u)=ad+Kd^2+o(d^2)$. In the coordinates
\eqref{eq:modes},
\[
 u=\sqrt{4d/3}\,h+\tfrac43\beta d\,q+o_{H^1}(d).
\]
\end{corollary}

\begin{proof}
By \eqref{eq:graph}, $\norm{z}_H=o(d)$. Equations \eqref{eq:Dlow},
\eqref{eq:z} and \eqref{eq:center} give $x=O(\sqrt d)$ and
$\norm{v}_H+\norm{u_1}_H=O(d)$. Since $\av{h^2e_\theta}=0$,
Cauchy--Schwarz applied to $(u-xh)(u+xh)$ gives
$\av{u^2e_\theta}=O(d^{3/2})$. Also
$\norm{u}_\infty\le C\norm{u}_H$ by integration from a zero of $u$.
The centroid identity now improves the bound on $\norm{u_1}_H$ to
$O(d^{3/2})$. As $C_D(h)=0$, the cubic is bounded by
\[
 C\bigl(x^2\norm{u-xh}_H+\norm{u}_W\norm{u-xh}_H^2\bigr)=O(d^2).
\]
Lemma~\ref{lem:taylor} therefore gives $d=3x^2/4+O(d^2)$.
The result follows from $x\ge0$ and \eqref{eq:z}.
\end{proof}

\section{Polygonal approximation and the longest boundary curve}
\label{sec:approx}

We now turn to the upper bound in Theorem~\ref{thm:main}. We first
record the continuity estimate that will be used at each modification
of a set. For $f\in L^1(\R^2)$ put
\[
 V(f)=\sup\left\{\int_{\R^2} f\diver X\dd x:
 X\in C_c^\infty(\R^2;\R^2),\ \norm{X}_\infty\le1\right\},
\]
so $P(E)=V(\ind_E)$. Define
\[
 N_s(f)=\frac12\int_{\R^2}|h|^{-2-s}
           \norm{f(\cdot+h)-f}_1\dd h .
\]

\begin{lemma}\label{lem:bv}
For integrable $f$ of finite variation,
\begin{equation}\label{eq:bv}
 N_s(f)\le C_s\norm{f}_1^{1-s}V(f)^s .
\end{equation}
For $E,F$ of finite measure and perimeter,
$|P_s(E)-P_s(F)|\le N_s(\ind_E-\ind_F)$.
\end{lemma}

\begin{proof}
The translation difference in $L^1$ is at most
$\min(2\norm{f}_1,|h|V(f))$. The second bound follows by integration
along lines for smooth functions and then by mollification. Indeed,
averaging translates of a test field shows that mollification does
not increase variation. Splitting the radial integral at
$\norm{f}_1/V(f)$ proves \eqref{eq:bv}, with the zero cases following
directly from the translation bound. Finally $N_s(\ind_E)=P_s(E)$
by changing variables, so the triangle inequality gives the assertion.
\end{proof}

We call a bounded open set polygonal if its boundary consists of
finitely many disjoint simple polygonal loops, with the set on one
side and the exterior on the other locally along each edge.

\begin{lemma}\label{lem:poly}
Every admissible $E$ has polygonal approximations $E_n$ of area $\pi$
with $P(E_n)\to P(E)$ and $P_s(E_n)\to P_s(E)$.
\end{lemma}

\begin{proof}
Mollify $\ind_E$ at scale $1/n$ and multiply by a smooth cutoff in
$[0,1]$ equal to one on $nB$, supported in $2nB$, with gradient bounded
by $C/n$. The resulting functions converge in $L^1$ to $\ind_E$ and
their gradient integrals are at most $P(E)+C|E|/n$. Interpolate their
values on square grids divided into right triangles. For fixed $n$ the
interpolants converge uniformly as the mesh tends to zero and their
supports stay in a fixed bounded set. Difference quotients on the
perpendicular sides bound the gradient error on each triangle by $C$
times the mesh size times the supremum of the Hessian. We thus obtain
continuous piecewise affine functions $f_n$ in $[0,1]$ with
\[
 \epsilon_n=\norm{f_n-\ind_E}_1\longrightarrow0,\qquad
 \int_{\R^2}|\nabla f_n|\dd x\le P(E)+o(1).
\]

Except at finitely many vertex values, a level $0<t<1$ consists of
segments continuing uniquely across edges into disjoint loops. The
perimeter of $\{f_n>t\}$ equals their total length, by the divergence
theorem and testing with outward normals localized away from the
vertices by disjoint smooth cutoffs. Slicing each nonflat triangle
perpendicularly to the gradient gives
\[
 \int_0^1 P(\{f_n>t\})\dd t=\int_{\R^2}|\nabla f_n|\dd x .
\]
Choose $\tau_n\downarrow0$ with $\epsilon_n/\tau_n\to0$. Some
nonexceptional level in $(\tau_n,1-\tau_n)$ has superlevel set $F_n$
with perimeter at most $(P(E)+o(1))/(1-2\tau_n)$, and
$|F_n\triangle E|\le\epsilon_n/\tau_n$. Testing each field in the
definition of $V$ gives the matching lower limit for the perimeters.
As $V(\ind_{F_n}-\ind_E)\le P(F_n)+P(E)$, Lemma~\ref{lem:bv}
gives convergence of fractional perimeters. Dilations by
$(\pi/|F_n|)^{1/2}\to1$ preserve both limits by homogeneity of
degrees $1$ and $2-s$.
\end{proof}

\subsection{The main curve}

Let $E$ be polygonal of area $\pi$ and let $d=D(E)>0$ be small.
Denote by $L_0$ the largest boundary length among the loops, by
$\Omega$ the interior of a loop of length $L_0$, and put
\[
 \ell=P(E)-L_0,\qquad R=L_0/(2\pi).
\]
Here and below $R$ denotes the constant speed of the main curve.

\begin{lemma}\label{lem:maincurve}
One has $\ell\le Cd$, $R=1+O(d)$, and
\begin{align}
 |E\triangle\Omega|&\le C\ell^2,\qquad
 V(\ind_E-\ind_\Omega)\le\ell,\label{eq:other}\\
 |P_s(E)-P_s(\Omega)|&\le C_s\ell^{2-s}.\label{eq:otherPs}
\end{align}
After a rigid motion, the counterclockwise parametrization
$\gamma:\T\to\partial\Omega$ of speed $R$ satisfies
\begin{equation}\label{eq:close}
 \norm{\gamma-e_\theta}_\infty\le C\sqrt d,\qquad
 \int_\T |\gamma'-e'_\theta|^2\dd\theta\le Cd .
\end{equation}
\end{lemma}

\begin{proof}
Identify the plane with $\mathbb C$. For any simple polygonal loop
$Y$ traversed counterclockwise at speed $R_Y$ on $\T$, let
$c_n=\av{Y(\theta)e^{-in\theta}}$. Green's formula for its enclosed
area $A_Y$ and Parseval's identity give
\begin{equation}\label{eq:parseval}
 \frac{A_Y}{\pi}=\av{\Impart(\overline Y Y')}
 =\sum_{n\in\Z} n|c_n|^2,\qquad
 R_Y^2=\sum_{n\in\Z}n^2|c_n|^2 .
\end{equation}
In particular $A_Y\le\pi R_Y^2$. The interiors of the boundary loops
cover $E$ up to a null set. Hence their lengths $L_i$ satisfy
\[
 4\pi^2\le\sum_i L_i^2\le L_0 P(E).
\]
As $P(E)=2\pi(1+d)$, this gives $\ell\le Cd$ and $R=1+O(d)$.

The remaining interiors have total area at most $\ell^2/(4\pi)$.
None can contain the longest loop, since then these interiors alone
would cover $E$ up to a null set. The longest loop consequently has
the same outward normal for $E$ and $\Omega$. Counting crossings from
infinity shows that their indicators agree almost everywhere outside
the remaining interiors. This proves the area estimate in
\eqref{eq:other}. The common flux along the longest loop cancels in
the variation of the difference, proving the other estimate.
Lemma~\ref{lem:bv} gives \eqref{eq:otherPs}.

For $Y=\gamma$, subtract the identities in \eqref{eq:parseval} to get
\[
 \sum_{n\in\Z}n(n-1)|c_n|^2=R^2-|\Omega|/\pi=O(d).
\]
Since $n^2\le2n(n-1)$ for integers $n\ne0,1$, it follows that
$|c_1|=1+O(d)$. Translate and rotate so that $c_0=0$ and $c_1=|c_1|$.
Parseval now gives the derivative bound in \eqref{eq:close}.
Integrating the derivative of the mean-zero difference
$\gamma-e_\theta$ gives the uniform bound.
\end{proof}

\section{Replacing arcs by chords}\label{sec:chords}

We work in the coordinates of Lemma~\ref{lem:maincurve}. To select
the arcs for replacement, let
\[
 f(\theta)=|\gamma'(\theta)-e'_\theta|^2,\qquad
 \eta=d^\nu,\qquad \nu=\frac{1-s}{4(2-s)} .
\]
Let $U$ be the union of all open arcs on which the average of $f$
exceeds $\eta^2$, and write $m=|U|$ for its angular measure.

\begin{lemma}\label{lem:arcs}
One has $m\le Cd/\eta^2$. For every component $I$ of $U$,
\begin{equation}\label{eq:local}
 \tfrac13\eta^2|I|\le\int_I f\dd\theta\le\eta^2|I|.
\end{equation}
In particular,
\begin{equation}\label{eq:small}
 m=o(\sqrt d),\qquad \frac{m^{1-s}}{\eta^2}\le C_s d^{(1-s)/2},
 \qquad \sqrt d=o(\eta).
\end{equation}
\end{lemma}

\begin{proof}
Cover a compact subset of $U$ by finitely many defining arcs.
Keep a longest arc, discard all intersecting it, and repeat. The
kept arcs are disjoint and their concentric triples cover the compact
subset. Its measure is thus at most $3\eta^{-2}\int_\T f\dd\theta$.
By \eqref{eq:close} this proves the bound on $m$, so $U\ne\T$ for
small $d$. Every defining arc meeting $I$ is contained in $I$.
The same covering argument inside $I$ gives the lower bound in
\eqref{eq:local}. An arc obtained by extending $I$ slightly past an
endpoint contains a point outside $U$ and has average at most
$\eta^2$. Passing to the limit gives the upper bound. Finally
$0<\nu<1/8$ and $(1-2\nu)(1-s)-2\nu=(1-s)/2$, proving
\eqref{eq:small}.
\end{proof}

Replace $\gamma$ on each component $I$ by its chord, parametrized
with velocity
\[
 v_I=|I|^{-1}\int_I\gamma'(\theta)\dd\theta .
\]
Call the resulting curve $\Gamma$. It is Lipschitz even for countably
many intervals. Indeed integrating the modified derivative from a point
outside $U$ recovers $\Gamma$, since every complete interval retains
its displacement. In particular $|\Gamma'|\le R$ almost everywhere.

\begin{lemma}\label{lem:chord}
The curve $\Gamma$ is a positively oriented simple radial graph and
\begin{equation}\label{eq:nearGamma}
 \norm{\Gamma-e_\theta}_\infty\le C\sqrt d,\qquad
 \norm{\Gamma'-e'_\theta}_\infty\le\eta+m .
\end{equation}
Its interior $G$ satisfies
\begin{align}
 \sigma:=L_0-P(G)&=\sum_I |I|(R-|v_I|)\ge0,\label{eq:save}\\
 |\Omega\triangle G|&\le Cm^2,\qquad
 V(\ind_\Omega-\ind_G)\le 2Rm,\label{eq:diff}\\
 |P_s(\Omega)-P_s(G)|&\le C_s m^{2-s},\qquad
 \big||G|-\pi\big|\le C(\ell^2+m^2).\label{eq:change}
\end{align}
\end{lemma}

\begin{proof}
The displacement is at most $2Rm$. On $I$, averaging the derivative
error using \eqref{eq:local} and estimating the oscillation of
$e'_\theta$ gives $|v_I-e'_\theta|\le\eta+|I|$. Off $U$ the
differentiation theorem gives $f\le\eta^2$ almost everywhere.
This proves \eqref{eq:nearGamma} by \eqref{eq:close} and
\eqref{eq:small}. The angle of $\Gamma$ has the lift
\[
 \alpha(\theta)=\theta+\arg(e^{-i\theta}\Gamma(\theta))
               =\theta+O(\sqrt d),
\]
using the branch of the argument near $1$. Almost everywhere
$\alpha'=\det(\Gamma,\Gamma')/|\Gamma|^2=1+o(1)$ uniformly, so
$\alpha$ induces an orientation-preserving bi-Lipschitz map of $\T$.
It follows that $\Gamma$ is a simple radial graph with positive
Lipschitz radius. Its perimeter equals length by \eqref{eq:flux},
which gives \eqref{eq:save}.

Each replaced arc and its chord lie in the closed ball of radius
$R|I|$ about the initial point of the arc. Outside these balls and
the two boundaries the straight homotopy from $\gamma$ to $\Gamma$
avoids the point under consideration. The winding numbers agree
there, and hence so do the interior indicators. This gives
$|\Omega\triangle G|\le C\sum_I |I|^2\le Cm^2$.

For either positively oriented parametrization $Y=\gamma,\Gamma$
the outward flux of $X$ equals
\[
 \int_\T X(Y(\theta))\cdot(Y_2'(\theta),-Y_1'(\theta))\dd\theta ,
\]
by the polygonal divergence theorem or \eqref{eq:flux} with a change
of angle. The integrands agree almost everywhere off $U$. For
$\norm{X}_\infty\le1$ the flux difference is at most
$\int_U(|\gamma'|+|\Gamma'|)\dd\theta\le 2Rm$. This proves
\eqref{eq:diff}, and \eqref{eq:change} follows by Lemma~\ref{lem:bv}
and \eqref{eq:other}.
\end{proof}

\subsection{Centering and normalization}

By \eqref{eq:nearGamma}, $G$ lies between the disks of radii
$1\pm C\sqrt d$. Its area centroid $b$ satisfies $|b|\le C\sqrt d$,
as follows by integrating the first moment over the excess and
missing parts of this annulus. Set
\begin{equation}\label{eq:normal}
 \kappa=(\pi/|G|)^{1/2}=1+O(\ell^2+m^2),\qquad
 \widehat G=\kappa(G-b),\qquad D_*=D(\widehat G).
\end{equation}
The angle $\psi$ of $\Gamma-b$ lifts to $\theta+O(\sqrt d)$, with
$1/2\le\psi'\le2$ by the same determinant formula. Thus
$\widehat G=G(u)$ with
\begin{equation}\label{eq:reparam}
 \kappa(\Gamma(\theta)-b)=c(1+u(\psi(\theta)))e_{\psi(\theta)},
 \qquad \norm{u}_\infty\le C\sqrt d,\quad \norm{u}_W\le C\eta .
\end{equation}
Indeed, the radius is $1+O(\sqrt d)$ and its derivative with respect
to $\psi$ is $\kappa\Gamma'\cdot e_\psi/\psi'=O(\eta+m+\sqrt d)$.
Dividing by the mean radius proves the bounds.

Apply \eqref{eq:modes} and \eqref{eq:z} to this centered graph,
then rotate all the modes back to the original coordinates. We keep
the notation $z$ for the resulting function of the polar angle.
The first two frequencies of $u$ have amplitudes $O(\sqrt d)$ by
\eqref{eq:reparam}, and the added fourth harmonic in $u-z$ has
amplitude $\beta x^2=O_s(d)$. Consequently
\begin{equation}\label{eq:finite}
 \norm{(u-z)'}_\infty\le C_s\sqrt d .
\end{equation}

\section{The upper bound for arbitrary sets}\label{sec:upper}

The change in fractional perimeter in \eqref{eq:change} must be
compared with the two negative terms available after chord replacement.
The first comes from the length saving \eqref{eq:save} and the second
from the graph estimate \eqref{eq:graph}.

\begin{lemma}\label{lem:absorb}
For all sufficiently small $d>0$, uniformly over the polygonal sets
above,
\begin{equation}\label{eq:key}
 \eta^2 m\le C_s\bigl(\sigma+\norm{z}_H^2\bigr).
\end{equation}
Consequently,
\begin{equation}\label{eq:absorb}
 \ell^{2-s}+m^{2-s}+\ell^2+m^2
 \le C_s d^{(1-s)/2}\bigl(\ell+\sigma+\norm{z}_H^2\bigr).
\end{equation}
\end{lemma}

\begin{proof}
By the lower bound in \eqref{eq:local},
\begin{align}
 \tfrac13\eta^2 m
 &\le\int_U|\gamma'-e'_\theta|^2\dd\theta \notag\\
 &\le 2\sum_I\int_I|\gamma'-v_I|^2\dd\theta
       +2\int_U|\Gamma'-e'_\theta|^2\dd\theta .
 \label{eq:split}
\end{align}
The first term measures the oscillation about the chord velocities.
Since $|\gamma'|=R$ almost everywhere, the variance identity gives
\begin{equation}\label{eq:variance}
 \sum_I\int_I|\gamma'-v_I|^2\dd\theta
 =\sum_I |I|(R^2-|v_I|^2)\le 2R\sigma .
\end{equation}

For the second term decompose the chord velocity on $I$ in the moving
frame about the new center,
\[
 \Gamma'=v_I=r e_\psi+t e'_\psi .
\]
By \eqref{eq:nearGamma} and $\psi=\theta+O(\sqrt d)$ we have
$t\ge1/2$. Therefore
\[
 |v_I|-t=\frac{r^2}{|v_I|+t},\qquad
 |t-1|\le C r^2+(R-|v_I|)+Cd,
\]
where $R=1+O(d)$. Since $|r|\le|v_I|\le R$ and
$|e'_\psi-e'_\theta|\le C\sqrt d$, squaring and integrating gives
\begin{equation}\label{eq:tangent}
 \int_U|\Gamma'-e'_\theta|^2\dd\theta
 \le C\left(\int_U r^2\dd\theta+\sigma+dm\right).
\end{equation}
In fact $r^4\le R^2r^2$ and
$(R-|v_I|)^2\le R(R-|v_I|)$. The radial part is the derivative of
the new radius. By \eqref{eq:reparam},
$r=(c/\kappa)u'(\psi)\psi'$ almost everywhere on $U$. Hence
\begin{equation}\label{eq:radialpart}
 \int_U r^2\dd\theta
 \le C\int_{\psi(U)}|u'(\varphi)|^2\dd\varphi
 \le C_s\bigl(\norm{z}_H^2+dm\bigr)
\end{equation}
by \eqref{eq:finite} and $|\psi(U)|\le2m$. Combining
\eqref{eq:split}--\eqref{eq:radialpart} and absorbing $C_sdm$ using
$d=o(\eta^2)$ proves \eqref{eq:key}.

Finally, \eqref{eq:small} gives
\[
 m^{2-s}=\frac{m^{1-s}}{\eta^2}\,\eta^2m
 \le C_s d^{(1-s)/2}\bigl(\sigma+\norm{z}_H^2\bigr),
\]
and $\ell^{2-s}\le C d^{1-s}\ell$ by Lemma~\ref{lem:maincurve}.
Since $\ell,m\le1$ for small $d$, these estimates also bound the
squares, proving \eqref{eq:absorb}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
It remains to prove the upper bound in \eqref{eq:rates}.
For a polygonal competitor, $P(G)$ is bounded by \eqref{eq:save},
and $P_s(G)$ is bounded by Lemma~\ref{lem:bv} and \eqref{eq:change}.
Thus dilation by $\kappa$ changes either perimeter by
$O_s(\ell^2+m^2)$. By \eqref{eq:otherPs}, \eqref{eq:save},
\eqref{eq:change} and \eqref{eq:normal},
\begin{align}
 D_* &= d-\frac{\ell+\sigma}{2\pi}+O(\ell^2+m^2),
 \label{eq:compareD}\\
 S(E)&\le S(\widehat G)
       +C_s\bigl(\ell^{2-s}+m^{2-s}+\ell^2+m^2\bigr).
 \label{eq:compareS}
\end{align}
We retain the length loss in the linear term. In the quadratic term,
\eqref{eq:Dlow} gives $D_*\ge0$, and $m\le Cd^{1-2\nu}$ and
$\ell\le Cd$ give
\begin{equation}\label{eq:square}
 D_*^2\le (d+Cd^{2-4\nu})^2\le d^2+Cd^{3-4\nu}.
\end{equation}
Since $3-4\nu>2+\nu$ and $\norm{u}_W\le Cd^\nu$, inserting
\eqref{eq:graph} into \eqref{eq:compareS} and using
\eqref{eq:absorb}, \eqref{eq:compareD} and \eqref{eq:square} yields
\begin{align*}
 S(E)&\le ad+Kd^2+C_s d^{2+\nu}
      -\frac a{2\pi}(\ell+\sigma)-c_s\norm{z}_H^2\\
 &\qquad +C_s d^{(1-s)/2}\bigl(\ell+\sigma+\norm{z}_H^2\bigr).
\end{align*}
For small enough $d$ the last coefficient is at most
$\min\{a/(4\pi),c_s/2\}$. This proves the upper bound with constants
independent of the numbers of edges and loops.

Now take any admissible $E$ with $D(E)=d>0$ sufficiently small.
Lemma~\ref{lem:poly} supplies area-normalized polygons $E_n$ with
$D(E_n)\to d$ and $S(E_n)\to S(E)$. For all sufficiently large $n$
the polygonal bound applies at $D(E_n)$ with the same constant.
Taking the limit and then the supremum gives
\[
 M_s(d)\le ad+Kd^2+C_s d^{2+\nu}.
\]
Together with the family \eqref{eq:family} this proves
\eqref{eq:rates}, and \eqref{eq:main} follows since $\nu>0$.
\end{proof}

\bibliographystyle{plain}
\bibliography{refs}
\end{document}